\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[paper=a4paper,textwidth=154mm,textheight=230mm,centering]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\DeclareMathOperator{\Add}{Add}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\val}{v}

\hypersetup{pdftitle={Section Lengths and Addition}}
\title{Section Lengths and Addition}
\date{}
\author{}

\begin{document}

\begin{abstract}
On the metrized multiplicative monoid of $\C_p$, every compatible
field law is algebraically closed. Any one topological field type
that occurs can realize every finite addition table of every other
type. Yet any two distinct laws have uniform distance one on the
closed unit ball. Three evaluations of sections of $\OO(1,1)$ on
$\mathbf P^1\times\mathbf P^1$ detect this distinction. Their truncated
cokernel length measures the valuation of $y-1-x$ up to a prescribed
depth, and the maximal readings at a single positive depth recover
addition. The proof uses the multiplicative tilt, its cyclotomic
projection and exact interpolation in a finite-dimensional space
of principal units. For complete mixed-characteristic fields
with $p$-divisible multiplicative group, a primitive $p$th root
of unity ensures the same rigidity. In its absence the integer $p$ of
a varying law gives an isometric coordinate on the open unit
ball of laws, whose image we determine by Kummer theory.
We also characterize the complete separable marked monoids
admitting algebraically closed laws and compute the uniform
valuation deficit of four-point jets.
\end{abstract}
\maketitle
\noindent\textbf{AI use:} This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.
\section{Introduction}

Fix multiplication and distance on $\C_p$. How many values of
addition determine its topological field type? Every finite table
of sums occurs for every compatible field type, even if one keeps
the usual addition on a prescribed finite extension of $\Q_p$.
By contrast, knowing all bounded sums with any uniform error
strictly below one determines the operation on the given set.

A small section matrix makes the distinction precise. On the
affine chart of two projective lines, the sections of $\OO(1,1)$
have evaluation row $(1,x,y,xy)$. Take the three points
$(0,t),(-t,0),(tx,ty)$, where $t$ has valuation $n>0$
and $x,y$ belong to the valuation ring. The minor in the first three
columns is $-t^2(y-1-x)$. Each other three-row minor has valuation at
least $3n$. The first two invariant valuations are $0$ and $n$.
Consequently the truncated cokernel length at depth $2n$ is
\[
                         2n+\min(n,v(y-1-x)).
\]
The three inputs use only multiplication, the named elements
$0,1,-1$ and a scale. Maximal readings at all depths select
the unique successor $y=1+x$, hence determine addition by
scaling. With fewer than three rows the lengths contain only
metric information.

Keep just the binary test for whether the length is $3n$.
For a fixed $t$ this records the leading-term addition relation
modulo $1+t\OO$. Its force depends on the field. For a complete
mixed-characteristic field with $p$-divisible multiplicative group
and a primitive $p$th root of unity, the test determines the full
law (Theorems~\ref{thm:field-map} and~\ref{thm:one-depth}).
Normalize $v(p)=1$. A congruence of depth $a>0$ improves under
$p$th powering to depth at least $\min(pa,1+a)$. Thus any choices
of representatives for the bounded sums give the same tilted
addition. The cyclotomic tower determines the primitive ideal
that recovers the sum downstairs. Naming the element $p$ also
suffices. Without a primitive $p$th root, the integer $p$ of
the varying law can move freely in the open ball about $p$
of radius $|p|$. We determine all of its possible positions
for laws at uniform distance less than one from the given law
(Theorem~\ref{thm:unmarked-untilts}).

Finite tables use the same tower in a different way. A finite
set of principal units lifts into a finite-dimensional $\Q_p$-space
in the tilt. We specialize an orthogonal basis in small balls
over a common copy of $\C_p$, imposing the exact sum equations
by the affinoid Nullstellensatz. The isometry on the span extends
while fixing the cyclotomic lattice, hence descends to the given
multiplicative metric (Theorem~\ref{thm:mutual-tables}). Together
with algebraic closedness of every compatible law on $\C_p$
(Theorem~\ref{thm:all-cp-laws}), this proves that every occurring
field type is dense both for finite agreement and in the
compact-open topology. Uniform convergence on the bounded chart
gives the discrete topology (Corollary~\ref{cor:compact-laws}).

The elementary local example $\Q_5(\sqrt5)$ and $\Q_5(\sqrt{10})$
already exhibits the freedom to change field type on a fixed
multiplicative metric. We explain this example and characterize the
complete separable marked monoids admitting algebraically closed field
laws. The higher-degree section calculation in the appendix gives a
quantitative form of the same projective incidence.

The marked power relation and the problem of addition on a metrized
multiplicative monoid arise in Scholze's lectures with Stefanich
\cite[Lecture XIII]{gestalten}. Scholze's arithmetic-differential
programme \cite[Section 1.2]{jugendtraum} supplies a broader motivation.
The geometric descent problem seeks a single addition map
over a cover of a relative Gestalt. Here we study operations
on a fixed metric set.
Connes--Consani's successor criterion \cite[Theorem 2.1]{connes}
provides the algebraic starting point. The numerical tilting argument
relates to the perfectoid bi-interpretation in \cite{biinterpret}; our
focus is the field law on a fixed metric set and its fixed
multiplicative projection.

\section{Section evaluations on two projective lines}\label{sec:four}
We begin with the evaluation maps themselves. Four arbitrary rows
determine incidence with the graph of a projectivity. The scaled
three-row evaluations then give a precise measurement of an affine
determinant, including its nonzero values.

Let $K$ be a field. For $x=(x_0:x_1)$ and $y=(y_0:y_1)$ in $\mathbf P^1(K)$,
consider the evaluation of sections of $\OO(1,1)$ at $(x,y)$:
\[
              (x_0y_0,\ x_1y_0,\ x_0y_1,\ x_1y_1).
\]
Four such rows give a square matrix $E$. Scaling homogeneous representatives
scales rows and has no effect on the rank. Denote the two-dimensional bracket
by $[x_i,x_j]=x_{i,0}x_{j,1}-x_{i,1}x_{j,0}$, and write $[ij]_x,[ij]_y$ for
the brackets of the two sequences.

\subsection{Projective incidence}
The determinant identity in the next theorem is the two-line case of
Connelly--Agarwal--Ergur--Thomas \cite[Theorem 4.1(3)]{connelly}; its expression
via brackets works in every characteristic.
\begin{theorem}[The four-point determinant]\label{thm:four}
Suppose that $x_1,\ldots,x_4$ are pairwise distinct and that $y_1,\ldots,y_4$
are pairwise distinct. Then
\begin{equation}\label{eq:fourdet}
 \det E=[12]_x[34]_x[13]_y[24]_y-[13]_x[24]_x[12]_y[34]_y.
\end{equation}
The matrix has rank three exactly when the four points belong to the graph of
one projective automorphism of $\mathbf P^1$; otherwise it has rank four.
In particular the four-point rank relation, with three distinct points
marked as $0,1,\infty$, recovers the field operations on the other points.
\end{theorem}
\begin{proof}
The determinant identity follows by multilinearity, or by reducing each
first triple to $(\infty,0,1)$ separately. In that frame the remaining
points are $(t,s)$ and the two sides of \eqref{eq:fourdet} both equal $t-s$.
Both sides transform by $(\det g)^2(\det h)^2$ under the two frame changes
$g,h\in\mathrm{GL}_2(K)$, and each is linear in every chosen homogeneous
representative. This proves the identity in all frames. The rank criterion
follows in the same frame.

Thus the relation names the action of every projective transformation:
three distinct source points and three distinct target points determine one,
and the relation recovers its effect on a fourth point. Over $\F_2$ the
three marked points already exhaust the line. The pointwise stabilizer of
$0,\infty$ consists of the multiplications $m_a$, identified by the image of
$1$. The identity together with the projectivities whose only fixed point
is $\infty$ consists of the translations. Indeed a projectivity fixing
$\infty$ is $x\mapsto cx+d$; for $c\ne1$ it has a finite fixed point, whereas
for $c=1$, $d\ne0$ it has none. Hence $T_a$ is recognized by its image $a$
of $0$. Evaluating these maps gives multiplication and addition on the affine line, with multiplication by zero supplied separately.
\end{proof}

\subsection{Valuation lengths}
Over a valued field one can replace ranks by truncated cokernel lengths.
These also measure distances.

Let $K$ now be a nontrivially valued field of rank one, $v$ its additive
valuation, $\OO$ its valuation ring. Choose a nonzero $\varpi$ with $v(\varpi)>0$
and normalize $v(\varpi)=1$. The two lines are copies of the same marked set; evaluations may repeat
points. For each projective point use a homogeneous
representative in $\OO^2$ with at least one unit coordinate. For an evaluation matrix $E$ over $\OO$, define its depth-$n$ length
for $n\in\Z_{>0}$ by
\begin{equation}\label{eq:length}
 \ell_n(E)=\sum_j\min(n,v(d_j)),
\end{equation}
where the $d_j$ are the invariant factors indexed by target rows
(padding by zeros when needed), and
$v(0)=+\infty$. This is a valuation length, equal to the ordinary module
length of the truncated cokernel with uniformizer normalization in the
DVR case when $\varpi$ is a uniformizer. The definition makes sense also for nondiscrete value groups.
Indeed choosing an entry of minimal valuation as pivot gives diagonal
invariant factors by elementary row and column operations over the valuation
ring; their valuations are recovered from the determinantal ideals. The
cokernel with $\varpi^n$ added to the relations is the sum of cyclic modules
$\OO/(d_j,\varpi^n)$, with valuation lengths exactly as in \eqref{eq:length}.

\begin{theorem}[Reconstruction from section lengths]\label{thm:num}
The depth lengths of the four-point evaluations determine the field
operations and the metric on the marked projective line in the following
explicit sense.
\begin{enumerate}
\item For four pairs with distinct projections as above,
\[
 \lim_{n\to\infty}\frac{\ell_n(E)}n=
 \begin{cases}1&\text{on a common projective-linear graph},\\
 0&\text{otherwise.}\end{cases}
\]
\item On the bounded affine chart $\OO$, provided $-1$ is marked and
multiplication by $-1$ is retained, the evaluation lengths read the addition
and multiplication relations directly. The four pairs
\[
 (\infty,\infty),\ (0,a),\ (-a,0),\ (b,c)\qquad(a\ne0)
\]
have determinant $a(c-a-b)$, and the four pairs
\[
 (\infty,\infty),\ (0,0),\ (1,a),\ (b,c)
\]
have determinant $ab-c$. Thus the vanishing relation in the first case
recovers $a+b=c$, and in the second recovers $ab=c$.
\item For four pairs $(\infty,\infty),(0,0),(1,1),(x,y)$ with arbitrary
projective $x,y$, put $\delta(x,y)=v([x,y])$ with primitive representatives.
Then $\ell_n(E)=\min(n,\delta(x,y))$. In particular, for $x,y\in\OO$,
\[
                 \ell_n(E)=\min(n,v(x-y)).
\]
For arbitrary distinct finite $x,y$,
$v(x-y)=\delta(x,y)-\delta(x,\infty)-\delta(y,\infty)$. The bounded chart
is detected by $\delta(x,\infty)=0$. Thus the lengths recover the full
metric with the depth parameter as scale.
\end{enumerate}
\end{theorem}
\begin{proof}
The slope of \eqref{eq:length} equals the number of zero invariant factors.
Theorem~\ref{thm:four} proves the first assertion. For the second, the first
row is $(0,0,0,1)$; the remaining rows are $(1,x,y,xy)$ in the displayed
affine coordinates. Expanding along the first row in the addition test gives
\[
 -\det\begin{pmatrix}1&0&a\\1&-a&0\\1&b&c\end{pmatrix}=a(c-a-b).
\]
The multiplication test gives
$-\det\left(\begin{smallmatrix}1&0&0\\1&1&a\\1&b&c\end{smallmatrix}\right)=ab-c$.
These identities hold even at repetitions of the indicated points. Zero
determinant is equivalent to unbounded depth length. The omitted case $a=0$
in the addition test gives the marked identity operation. In the third test the first three rows have a unit three-by-three minor
and the determinant is, up to sign, the bracket of the primitive
representatives. The valuations are $0,0,0,\delta(x,y)$. For finite
points normalize $(1,x)$ by dividing by a coordinate of maximal norm.
The resulting bracket has valuation
$v(x-y)-\min(0,v(x))-\min(0,v(y))$ and the bracket with infinity has
valuation $-\min(0,v(x))$. This proves the claimed formula, with equality
of points detected by infinite depth. The scale of the metric is the
norm of the chosen $\varpi$.
\end{proof}

Bounded pairs determine all sums by simultaneous scaling. At finite
depth a nonzero determinant may give the same length as a zero one;
all depths distinguish the two.

\subsection{Three affine points}

Write $P_i=(a_i,b_i)\in\OO^2$, $i=0,1,2$, and put
\[
                   A(P)=\det\begin{pmatrix}
                   1&a_0&b_0\\1&a_1&b_1\\1&a_2&b_2
                   \end{pmatrix}.
\]
We call the triple primitive if some coordinate difference between two
of its points is a unit.

\begin{lemma}\label{lem:affine-area}
For a primitive triple and $t=\varpi^n$, $n\ge1$, let $E(tP)$ be the
three-row evaluation at $(ta_i,tb_i)$. Then
\begin{equation}\label{eq:affine-area}
             \ell_{2n}(E(tP))=2n+\min(n,v(A(P))).
\end{equation}
In particular the lengths for all $n$ determine $v(A(P))$.

Over a discrete valuation ring with uniformizer $\varpi$, let $h$ be
the least valuation of all coordinate differences of an arbitrary triple.
If the points are not all equal, form the primitive normalized triple
$P'_i=\varpi^{-h}(P_i-P_0)$. For any positive integer $m$,
\begin{equation}\label{eq:affine-depth}
 \min(m,v(A(P)))=
 \begin{cases}
  m,&m\le 2h,\\
  2h+\ell_{2n}(E(\varpi^n P'))-2n,&m>2h,\quad n=m-2h .
 \end{cases}
\end{equation}
If all three points coincide the value is $m$.
\end{lemma}
\begin{proof}
The first invariant factor is a unit because the first column is one.
Every two-row minor of the scaled evaluation is divisible by $t$,
and a primitive coordinate difference gives a minor of valuation $n$.
Thus the second invariant valuation is $n$. The minor in the first
three columns is $t^2 A(P)$. Every other maximal minor has a factor
$t^3$ since the four column weights are $0,1,1,2$.
The sum of the three invariant valuations is the least valuation
of a maximal minor, with infinity allowed. Subtracting $n$ and
truncating at $2n$ gives \eqref{eq:affine-area}.
Subtracting $P_0$ from each affine coordinate preserves the determinant,
and dividing both coordinate columns by $\varpi^h$ divides it by
$\varpi^{2h}$. Apply \eqref{eq:affine-area} at $n=m-2h$ if this is
positive. If it is nonpositive the determinant is already divisible
by $\varpi^m$.
\end{proof}

\begin{theorem}[Three-row section evaluations]\label{thm:three}
Keep multiplication and the metric on the field. For $x,y\in\OO$ and
$t=\varpi^n$, $n>0$, evaluate $\OO(1,1)$ at
\[
                 (0,t),\quad(-t,0),\quad(tx,ty).
\]
Then
\begin{equation}\label{eq:three}
       \ell_{2n}=2n+\min\{n,v(y-1-x)\}.
\end{equation}
These lengths for $n\ge1$ recover addition. On the other hand all
two-row depth lengths depend only on the already given metric.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:affine-area} to the primitive triple
$(0,1),(-1,0),(x,y)$, whose affine determinant is $-(y-1-x)$.
This gives \eqref{eq:three}.

The unique multiplicative involution is the point $-1$ if present,
and otherwise the sign is $1$. Formula \eqref{eq:three} recovers
the successor for bounded $x$ by asking for the unique bounded $y$
giving the maximum $3n$ at every depth. For a general nonzero pair,
factor out a summand of maximal norm and use the recovered bounded
successor. Zero needs no test.

For two rows, independent integral changes of projective frame send
the first pair to $(0,0)$. If the second pair has primitive coordinates
$(a:b),(c:d)$, the second invariant valuation is the minimum of
$v(bc),v(ad),v(bd)$, hence $\min(v(b),v(d))$ by primitivity. In the
original frame it is therefore
$\min(\delta(x_1,x_2),\delta(y_1,y_2))$.
The first invariant factor is a unit. These two valuations depend only
on the metric: for finite distinct points the earlier bracket formula is
equivalently $\delta(x,y)=v(x-y)-\min(0,v(x))-\min(0,v(y))$,
and $\delta(x,\infty)=-\min(0,v(x))$.
\end{proof}

\paragraph{Leading terms.}
For the scale $t$ in Theorem~\ref{thm:three} put $I=t\OO$ and write $[z]$ for the class of $z$ in the Krasner
hyperfield $K/(1+I)$, with $[0]=0$. For bounded $x,y$ the maximal
reading in \eqref{eq:three} is equivalent to
\[
                 [y]\in[1]\boxplus[x].
\]
Indeed if $y=1+x+e$ with $e\in I$, replace the representative
$1$ by $1+e$. Conversely, if $y(1+e_0)=(1+e_1)+x(1+e_2)$
with $e_i\in I$, then $y-1-x\in I$. The same equations apply
when $x$ or $y$ is zero. Scaling by a larger summand treats
arbitrary pairs. Thus the maximal readings record the leading-term
addition relation of a single valuation quotient. Compare
\cite[Section 2]{flenner}, \cite[Example 4.11]{linzi} and
\cite{lee} for leading-term structures and the reconstruction
of discretely valued fields from valued hyperfields.

\begin{corollary}[Anonymous projective coordinates]\label{cor:anonymous}
Suppose two copies of a full projective line over a valued field
are given as sets, with the four-point rank relation and the
two-row depth lengths, allowing repetitions. The data recover
the topological field up to isomorphism, and the two lines up
to independent projective frames. The rank relation can be
replaced by the higher-jet profile of Theorem~\ref{thm:jet-profile}
at $\rho=2/3$.
\end{corollary}
\begin{proof}
Pair ordered quadruples of distinct points on the two lines
by the four-point relation. This pairs precisely quadruples of
equal cross ratio. Within one line two quadruples have the
same cross ratio exactly when they share a paired quadruple
on the other line. Adjoin the three formal frame values to
the resulting set of classes. Choosing an ordered triple on
a line identifies the remaining points with these classes.
The projectivity taking a prescribed triple to another is
recovered by matching the cross ratio for the fourth point.
Thus the multiplications and translations of
Theorem~\ref{thm:four} recover the field on the class set.

To recover the topology, repeat the second coordinate of an
evaluation pair. Its two-row depth length is then
$\min(n,\delta(x_1,x_2))$ by the two-row formula in the
proof of Theorem~\ref{thm:three}. This gives the chordal
metric topology on each original projective line. Every
projective frame map is a homeomorphism, so the topology
passes to the class field. Its valuation ring is the
set of power-bounded elements and its open maximal ideal
is the set of topologically nilpotent elements.
\end{proof}

Appendix~\ref{app:jets} computes the full limiting profile of the
section-length deficit in higher bidegrees. In particular at the
jet threshold $2/3$ the normalized deficit is $1/162$ on a
projective-linear graph and zero off it. Thus the four-point
incidence has a numerical form independent of the degree of the
section space.

\section{Metrized monoids and field laws}\label{sec:field-laws}

How much freedom remains if only the metrized multiplicative monoid
is specified, without the section lengths?

Take $K=\Q_5(\sqrt5)$ and $K'=\Q_5(\sqrt{10})$, and normalize both absolute
values by $|5|=1/5$. These fields are not isomorphic as valued fields. A continuous isomorphism
fixes $\Q_5$, and $2$ is not a square in $\Q_5(\sqrt5)$: squaring
$a+b\sqrt5$ forces $ab=0$, and neither $a^2=2$ nor $5b^2=2$ has a solution
in $\Q_5$.
Put $\pi=\sqrt5$ and $\pi'=\sqrt{10}$. Every nonzero element of $K$ can be
written uniquely as
\[
 x=\pi^n\zeta\exp(w),\qquad
 n\in\Z,\quad \zeta\in\mu_4,\quad w\in\pi\OO_K.
\]
Here exponential converges since $\val_5(w)\ge 1/2>1/4$. The same statement
holds in $K'$. There is an additive isometry $L:K\to K'$ carrying
$a+b\pi$ to $a+b\pi'$ for $a,b\in\Q_5$: the valuations of the two terms
are incongruent modulo $\Z$. It carries $\pi\OO_K$ onto $\pi'\OO_{K'}$.
Consequently
\begin{equation}\label{eq:first}
 \pi^n\zeta\exp(w)\longmapsto (\pi')^n\zeta\exp(Lw)
\end{equation}
is a multiplicative bijection. It preserves both norms and distances.
For this last assertion it suffices to measure the distance of each unit to
$1$. A unit with nontrivial residue has distance $1$; for a principal unit
$\exp(w)$ the distance is $|w|$. Thus \eqref{eq:first}, extended by zero, is an
isometry preserving the marked roots of unity and inducing the identity on the
residue field. Pulling addition on $K'$ back along it gives a second field
addition on the very same metrized monoid as $K$.

The integer $5$ is a square in the first field law and not in the second.
Indeed the point named by $5$ in the second law is $\pi^2/2$: the comparison
sends it to $(\pi')^2/2=5$.
The point named by $5$ in the first field maps to $10$ in the second.

\subsection{Successor maps}
\begin{definition}
A metrized multiplicative monoid $M$ in this paper has the form $G\sqcup\{0\}$
for an abelian group $G$, with $0$ absorbing, an ultrametric $d$, and
$d(ax,ay)=N(a)d(x,y)$ where $N(a)=d(a,0)$ and $N(1)=1$.
A compatible addition is a field addition on this set for which the given
multiplication is the field multiplication and $d(x,y)=N(x\ominus y)$.
We always distinguish the points of $M$; a compatible addition is a binary
operation, not an isomorphism class of fields. Extra markings and prescribed
residue addition, when imposed, are part of the data.
\end{definition}

A successor map determines addition. We use the criterion of
Connes--Consani \cite[Theorem 2.1]{connes}, in its isometric form. For $a\in G$ write $m_a(x)=ax$.
\begin{theorem}[Successor maps; Connes--Consani]\label{thm:successor}
Compatible additions on $M$ are in natural bijection with bijective
isometries $s:M\to M$ satisfying $s(0)=1$ and
\begin{equation}\label{eq:commuting}
 [m_as m_a^{-1},m_bs m_b^{-1}]=1\qquad(a,b\in G).
\end{equation}
Equivalently they are the abelian subgroups of $\operatorname{Isom}_d(M)$ acting simply
transitively on $M$ and normalized by $G$ acting by similarities. An additional marking of the
negative of $1$ prescribes $s(-1)=0$.
\end{theorem}
\begin{proof}
Given $s$, set $T_0=\id$ and $T_a=m_as m_a^{-1}$ for $a\ne0$. All $T_a$
are isometries, $T_a(0)=a$, and the displayed commutation rule holds also
when one index is zero. Define $a\oplus b=T_a(b)$. Evaluation at zero shows
$T_a(b)=T_b(a)$, hence symmetry. Moreover
\[
 T_a(T_b(c))=T_a(T_c(b))=T_c(T_a(b))=T_{a\oplus b}(c),
\]
where the first and last equalities use symmetry. Thus the maps compose by
$T_aT_b=T_{a\oplus b}$, which gives associativity. The identity is zero and
bijectivity of $T_a$ gives an inverse for every $a$. The equality
$m_zT_am_z^{-1}=T_{za}$ for $z\ne0$ follows directly from their definition,
so multiplication distributes over the new addition. Since translations
are isometries, $d(x,y)=d(x\ominus y,0)$. We have constructed a compatible
field addition, with $s=T_1$. Conversely, in any compatible field law all
these identities hold for its translations. For a simply transitive abelian
isometry group normalized by $G$, the unique group element sending zero to
one gives $s$; its conjugate by $m_a$ is the unique element sending zero to
$a$. These constructions are inverse.
\end{proof}

\subsection{Principal units}
Multiplicative isometries act on the laws by conjugating the translations.
The principal-unit subgroup isolates a family of such isometries. Put
\[
 U=\{u\in G:d(1,u)<1\},\qquad U_s=\{u\in G:d(1,u)<s\}\quad(0<s\le1),
 \qquad Q_M=G/U.
\]
Each $U_s$ is a subgroup: both factors have norm one, and the
ultrametric inequality bounds $d(1,uv)$ by the greater of the two distances.
Inversion preserves distance to $1$ for norm-one elements. For the role of filtered principal units in local fields see
Pagano \cite[Theorem 1.2]{pagano}. Thus there is a
filtered extension $E$ of abelian groups
\begin{equation}\label{eq:extension}
 1\longrightarrow U\longrightarrow G\longrightarrow Q_M\longrightarrow1.
\end{equation}

\begin{lemma}[The principal-unit filtration]\label{lem:metric}
The extension \eqref{eq:extension}, the norm on $Q_M$, and the filtration
$(U_s)_{0<s\le1}$ determine the metric. In particular any automorphism of
$G$ inducing the identity on $Q_M$ and preserving all $U_s$ in both directions
extends uniquely to a multiplicative isometry of $M$.
\end{lemma}
\begin{proof}
The distance between points of unequal norm is the greater norm. For equal
norms it is $N(x)d(1,y/x)$. If $y/x\notin U$, its distance to $1$ is exactly
one. Otherwise this distance is the infimum of those $s$ with $y/x\in U_s$.
Distances involving zero are the given norms.
\end{proof}

\subsection{Kummer towers}

Suppose now that $G$ is divisible and that a compatible system of roots
$\zeta_n$ is specified by a homomorphism $\Q/\Z\to G$. We impose the
power identity from the definition of the multiplicative Gestalt
\cite[Lecture XIII]{gestalten}:
\begin{equation}\label{eq:kummer-metric}
 d(x^n,y^n)=\prod_{j=0}^{n-1}d(x,\zeta_n^j y).
\end{equation}
In the following, the cyclotomic marking is of one of three types. Either
every nonzero element of $\Q/\Z$ maps to a root at distance $1$ from $1$, or there is
one prime $p$ such that all nonzero prime-to-$p$ torsion elements are so separated and the
$p$-primary roots all lie in $U$. In the latter case the $p$-primary
marking is either trivial or injective. The same separation holds for
roots whose order is divisible by a prime other than $p$. These are the
three cyclotomic norm loci of interest here.

\begin{proposition}\label{prop:kummer}
In these circumstances $U$ is divisible. For $n$ prime to the exceptional
prime (for every $n$ if there is none), the square
\[
 \begin{array}{ccc}
 G&\xrightarrow{[n]}&G\\
 \downarrow&&\downarrow\\
 Q_M&\xrightarrow{[n]}&Q_M
 \end{array}
\]
is Cartesian, where $[n]$ denotes the $n$th power. In particular the
$n$-power root towers of $G$ are pulled back from those of $Q_M$.
The torsion subgroup of $Q_M$ has a canonical lift to $G$, given by the
separated roots of unity.
\end{proposition}
\begin{proof}
If $u\in U$ and $a^n=u$, all the factors of $d(a^n,1)$ in
\eqref{eq:kummer-metric} are at most one, and at least one is less than
one. Hence $a/\zeta_n^j\in U$ for some $j$, giving divisibility. For the
specified $n$, there is only one possible factor of distance less than
one when both arguments are in $U$. The power map on $U$ is therefore
an isometry, hence bijective. Given $g\in G$ and $q\in Q_M$ with
$q^n=[g]$, choose a lift $a$ of $q$. There is a unique $b\in U$ with
$b^n=g/a^n$. The unique root of $g$ lifting $q$ is $ab$. Cartesian
squares compose and are preserved by inverse limits, giving the tower
assertion. Finally any torsion class in $Q_M$ lifts to a torsion element
of $G$ by divisibility of $U$. Identity \eqref{eq:kummer-metric} with
$x^n=y^n=1$ implies that every root of unity is one of the marked
roots. On the exceptional locus the prime-to-$p$ marked subgroup maps injectively and accounts for all torsion in $Q_M$; on the separated locus use the entire marked subgroup.
\end{proof}

\subsection{Embedding into an algebraically closed field}

The preceding constructions do not require addition. We can in fact
realize the whole metrized monoid in an algebraically closed field.

\begin{theorem}[Relative field realization]\label{thm:mon-realization}
Let $M$ satisfy the hypotheses of Proposition~\ref{prop:kummer},
including \eqref{eq:kummer-metric}.
Let $H\subset G$ be a divisible subgroup containing all marked
torsion. Suppose $H$ is multiplicatively and isometrically embedded
in an algebraically closed nontrivially valued field $E$, carrying
the entire specified homomorphism $\Q/\Z\to H$ to a compatible
cyclotomic system of $E$. In particular the characteristic and residue
characteristic are $(0,0)$, $(p,p)$ or $(0,p)$ according to the
separated, collapsed or injective locus; in characteristic $p$ the
$p$-primary system is the trivial one.
Then $M$ embeds multiplicatively and isometrically in a complete
algebraically closed valued extension of $E$, over $H$.
If $M$ is complete, its image is closed.
In particular every such $M$ embeds into an
algebraically closed complete field of characteristic and residue
characteristic $(0,0)$, $(p,p)$ or $(0,p)$ on the separated,
collapsed and injective loci respectively.
\end{theorem}
\begin{proof}
The quotient $G/H$ is torsion-free: an element with a power in
$H$ differs from a root in $H$ by marked torsion. For a finite
list, take a free basis of the group generated by its classes and
write the entries as Laurent words over $H$. This retains their
multiplicative identities. We realize their finite distance diagram
with arbitrarily small error inside $E$.

Induct on the independent basis representatives, the last of which
we call $y$. After dividing out common factors, distances involving
$y$ reduce to its norm and distances $d(y^a,b)$ with $a>0$ and
$b$ an earlier word. Replacing earlier basis generators by suitable
roots of a common multiple of the exponents and using divisibility
of $H$ expresses each $b$ as $c^a$. The power identity reduces
these tests to distances from $y$ to finitely many centres
$\zeta_a^i c$, together with zero. Choose a closest centre $c_0$;
then for every listed centre $c$,
\[
        d(y,c)=\max\{d(y,c_0),d(c_0,c)\}.
\]
Take a slightly perturbed positive radius in $|E^\times|$, distinct
from all the given intercentre distances. This is possible since
$E$ is algebraically closed and nontrivially valued. Realize the
previous generators accurately enough to preserve the strict
comparisons to this radius. If $C_0$ represents $c_0$, take
$Y=C_0+u$ with $|u|$ equal to the perturbed radius. The strict
ultrametric comparisons give the required approximations.
Choosing the radius away from the distance to the zero centre
ensures $Y\ne0$. All other words are determined multiplicatively.

Take an ultrafilter on the directed set of finite diagrams and
increasing precisions containing the tails. In the ultraproduct
of $E$ take the elements of bounded norm and quotient by those
of norm tending to zero. This is a real-valued field, as a
positive limiting norm permits a bounded inverse. The diagram
realizations give an isometric group embedding fixing $H$;
complete it by zero. The field is algebraically closed because
roots of monic polynomials with bounded coefficients are uniformly
bounded. Its completion remains algebraically closed: approximate
any monic polynomial by monic polynomials over the field, choosing
successive roots within the degree-th root of the error at the
preceding root. The resulting Cauchy root sequence has a limit.
If $M$ is complete, its embedded image is closed.

For the absolute assertion take $H$ equal to the marked torsion.
In the injective $p$-primary case put $\delta=-\log d(1,\zeta_p)$.
The power identity gives depth $\delta/p^{j-1}$ for primitive
$p^j$-roots: all such roots have the same depth, by prime-to-$p$
powering, and the $p$-power identity forces the successive ratio.
Thus $\C_p$, with its norm rescaled to $v(p)=(p-1)\delta$,
realizes $H$. On the collapsed and separated loci use the completed
algebraic closure of $\F_p((T))$ and of $\Q((T))$ with the $T$-adic
norm, respectively. Their root readings are exactly the prescribed
ones. Apply the relative construction.
\end{proof}

\subsection{The metric tilt of a monoid}

The power identity also relates the existence problems in the two
characteristics. Assume that $M$ is complete and the exceptional $p$-primary marking is
injective, and put $\delta=-\log d(1,\zeta_p)>0$.

\begin{theorem}\label{thm:ordinary-metric-tilt}
The inverse limit $P=\varprojlim_{[p]}M$, with its coordinatewise
multiplication, is a complete metrized monoid with distance
\[
                  d_P(X,Y)=\lim_j d(x_j,y_j)^{p^j}.
\]
Its $p$th power is invertible, its $p$-primary marking is trivial,
and its prime-to-$p$ marking is the compatible lift of that of $M$.
Put $\varepsilon=(1,\zeta_p,\zeta_{p^2},\ldots)$. The projection
$q:P\to M$ is surjective, and its nonzero fibres are the
$\varepsilon^{\Z_p}$-orbits. With Haar probability measure $da$,
\begin{equation}\label{eq:haar-metric}
            \log d(qX,qY)=\int_{\Z_p}\log d_P(X,\varepsilon^aY)\,da .
\end{equation}
A compatible algebraically closed complete field law exists on $M$
if and only if one exists on $P$ in characteristic $p$.
\end{theorem}
\begin{proof}
For points of unequal norm the distance formula follows from the
norms alone. Otherwise divide by the second point and let
$h_j=-\log d(x_j/y_j,1)$ for nonzero points. The factors in
\eqref{eq:kummer-metric} about the $p$th roots of one show that
\[
 h_{j-1}=ph_j\ (h_j<\delta),\qquad
 h_{j-1}\ge h_j+(p-1)\delta\ (h_j\ge\delta).
\]
Equality holds in the second relation for $h_j>\delta$. If any
coordinate differs, its depth is finite. The second relation then
forces a later depth below $\delta$, after which $p^jh_j$ is
constant. This proves existence and separation. Ultrametricity
and similarity pass to the limit. The limit topology agrees
with the countable inverse-limit topology: in one direction, a
cutoff $a$ for $p^jh_j$ with $a<p^j\delta$ is detected at
coordinate $j$; in the other, setting $s=\lim p^jh_j$, the preceding
inequalities give, by iteration,
\[
              h_j\ge\min_{k\ge0}
                 \left(k(p-1)\delta+\frac{s}{p^{j+k}}\right).
\]
The right side tends to infinity as $s$ increases. A Cauchy
sequence therefore has compatible coordinate limits, and the same
cutoff comparison proves convergence to that tuple. These
arguments extend to arbitrary norms by multiplicative similarity
and to zero by the norm. This gives completeness.

Shifting the sequence inverts the $p$th power. Roots of degree
prime to $p$ can be chosen at coordinate zero and continued
compatibly, since $[p]$ permutes the corresponding marked finite
group. The power identity passes to the limit, including the
collapsed $p$-marking. Divisibility gives surjectivity of $q$.
Every ratio in the kernel of $q$ is a tower of $p$-power roots
by the power identity, hence a unique power $\varepsilon^a$.

When the projected points are distinct, the open stabilization
conditions $h_j<\delta$ cover the compact set of all $p$-adic
rotations. One common $j$ works for the translates at equal norm.
Averaging at that level gives the logarithm of the degree-$p^j$
power identity, which is \eqref{eq:haar-metric}. If the
projections agree and are nonzero, translate their ratio into the
kernel. The depth of $\varepsilon^a$ for $a\ne0$ is
$p^{1+v_p(a)}\delta$. The shell with $v_p(a)=k$ has measure
$(p-1)/p^{k+1}$, so each shell contributes $(p-1)\delta$ to
the negative integral. The negative logarithmic integral diverges, giving distance zero. For zero points the
norm gives the formula directly.

If $P$ carries an algebraically closed field law of characteristic
$p$, its ring of integers $S$ gives the Witt vector
\[
                   \xi=\sum_{i=0}^{p-1}[\varepsilon^{1/p}]^i
                     \in W(S).
\]
Modulo $p$ it has positive valuation $(p-1)\delta$, and modulo
the residue ideal it is the Witt integer $p$. Thus it is primitive
of degree one. The perfectoid correspondence gives the valued field
$\operatorname{Frac}(W(S)/(\xi))$ with ring of integers $W(S)/(\xi)$,
tilt $P$ and $v(p)=(p-1)\delta$. It is complete and algebraically
closed by \cite[Theorem 3.5.3 and Lemma 3.5.5]{kl}, rescaling the
norm to $|p|=p^{-1}$ there and back here. See also
\cite[Proposition 4.7]{biinterpret} for the valuation and inverse
maps. Every element has a compatible tower of $p$th roots, so
sharp is surjective.
The image $z$ of $[\varepsilon^{1/p}]$ satisfies
$1+z+\cdots+z^{p-1}=0$. Since the untilt has characteristic zero,
$z\ne1$ and $z$ has exact order $p$. The images of
$[\varepsilon^{1/p^j}]$ therefore have exact order $p^j$ and
give the specified compatible tower. Its multiplicative fibres and its metric
are therefore those in \eqref{eq:haar-metric}. Transport the field
law along this quotient identification. Conversely any algebraically
closed compatible law on $M$ has residue characteristic $p$ and
characteristic zero, and ordinary tilting gives precisely the
coordinate limit above.
\end{proof}

\subsection{When the monoid itself is a field}

For a complete separable monoid of the kind in
Proposition~\ref{prop:kummer}, write $\Gamma=-\log N(G)$,
$D=\ker(N:Q_M\to\R_{>0})$ and $U_{\ge a},U_{>a}$
for the principal depth cuts at $a>0$. Write $p=0$ on the
separated locus, and use the exceptional prime on the other loci.

\begin{lemma}[Extension of isometries]\label{lem:space-extension}
Let $V,V'$ be separable complete ultrametric normed vector spaces
over $\Q$ with the trivial absolute value or over $\Q_p$.
Suppose that for every $r>0$ the spaces
$V_{\le r}/V_{<r}$ and $V'_{\le r}/V'_{<r}$ have the same dimension
over the residue field of the scalars. A linear isometry between
finite-dimensional subspaces extends to a surjective linear isometry
$V\to V'$.
\end{lemma}
\begin{proof}
A finite-dimensional subspace admits best approximations.
Over $\Q_p$ bounded closed balls in that subspace are compact.
Over trivially valued $\Q$ a strictly improving sequence of
approximations has successive differences of strictly decreasing
norm, hence linearly independent; finite dimension forbids this.
Subtract a best approximation to a new vector $x$ in the existing
subspace. The remainder is orthogonal to that subspace: adding a
vector of smaller or greater norm gives the maximum by the
ultrametric inequality, and cancellation at equal norm would
contradict minimality. In particular finite-dimensional subspaces
have orthogonal bases, extending any given orthogonal basis of a
subspace.

At the norm of the remainder its initial class lies outside the
subspace grade. The isometry matches the dimensions of the
subspace grades; the ambient dimension hypothesis therefore
permits a remainder with the same norm and initial class outside
the image grade. Orthogonality extends the isometry across the
new vector. Alternate this step along dense countable sets in
both spaces, then complete.
\end{proof}

\begin{theorem}\label{thm:own-monoid-addition}
A compatible algebraically closed field law on $M$ exists exactly
when the following conditions hold:
\begin{enumerate}
\item $D$ is the multiplicative group of a countable algebraically
closed field $k$ of characteristic $p$, respecting the residual
marks and any prescribed residue addition,
\item for each $a>0$ the group $U_{\ge a}/U_{>a}$ is zero if
$a\notin\Gamma$ and is isomorphic to $(k,+)$ if $a\in\Gamma$.
\end{enumerate}
\end{theorem}
\begin{proof}
For a valued field the leading term of $u-1$ after division by
an element of value $a$ identifies the indicated grade with
the residue additive group. The open residue cosets and the
value shells are countable in a separable metric field.

First consider the equal characteristic cases. Form the fraction
field of the group algebra $k[\Gamma]$ with the least-exponent
valuation and take the completion of its algebraic closure.
This is a separable algebraically closed field with residue field
$k$ and value group $\Gamma$: the starting groups already have
algebraic closure and divisibility, respectively, and completion
preserves both. For $\Gamma=0$ use the trivially valued field $k$;
the grade condition forces $U=1$.

For nontrivial $\Gamma$ compare the principal groups of $M$ and
of this field as valued vector spaces. In equal characteristic zero,
$U$ is uniquely divisible and $v(u^r)=v(u)$ for $r\in\Q^\times$,
where $v(u)=-\log d(u,1)$. Thus it is a valued vector space over
trivially valued $\Q$. In characteristic $p$, $U$ is again uniquely
divisible but $v(u^p)=pv(u)$; $w(u)=\log_p v(u)$ is homogeneous
for the $p$-adic scalar valuation. Prime-to-$p$ powers preserve
$v$. Completeness extends rational powers uniquely to $\Q_p$ by
continuity, making $U$ a valued $\Q_p$-vector space. Their
initial-form grades have
the same dimensions over the respective residue scalar fields by
the hypothesis. Apply Lemma~\ref{lem:space-extension} to obtain a surjective
isometry of the principal groups, using the norm $1/v(u)$ in
both cases, with norm zero at the group identity.
Combine it with splittings of $G\to Q_M$ and $Q_M\to\Gamma$.
Indeed $U$ and $D$ are divisible, hence injective as abelian
groups. On the torsion of $D$ the first splitting is forced
by the marks, since $U$ is torsion-free. The same holds in
the field model.
The resulting multiplicative isometry transports addition.

In the mixed case use Theorem~\ref{thm:ordinary-metric-tilt}.
The power tower remains separable by its countable inverse-limit
topology. Its value and residual groups are unchanged. For
$a>0$ choose $j$ with $a/p^j<\delta$. At that cutoff stabilization
identifies the weak and strict depth conditions at $a$ on the
tilt with those at $a/p^j$ in coordinate $j$. Surjectivity
identifies the corresponding grades. Since $\Gamma$ is divisible,
the two hypotheses pass to the characteristic-$p$ monoid.
Give it the equal-characteristic law just constructed and untilt.
\end{proof}

For the following obstruction compare Chojecki \cite[Proposition 9.7]{chojecki}.
Remove the principal-unit factor from a nontrivially
valued algebraically closed field of equal characteristic zero,
retaining the divisible value group, residue multiplicative group,
marks and zero. Equip distinct nonzero elements with distance
the larger of their norms. This monoid satisfies the marked power
identity: at equal norm, if two $n$th powers are equal exactly
one marked rotation makes the corresponding factors equal,
and otherwise all factors have the common norm. But it has no
compatible addition, since for $0<N(t)<1$ the point $1+t$
would be a nonidentity principal unit.

The principal-unit group also acts on the laws when they exist.

\subsection{Transport of field laws}

\begin{theorem}[Principal-unit shears]\label{thm:shear}
Every $h\in\Hom(Q_M,U)$ defines a multiplicative isometry
\begin{equation}\label{eq:shear}
 \theta_h(0)=0,\qquad \theta_h(x)=x h([x]).
\end{equation}
If a compatible addition $+$ is given, these isometries act on compatible
additions by
\begin{equation}\label{eq:transport}
 x\oplus_h y=\theta_h^{-1}(\theta_h(x)+\theta_h(y)).
\end{equation}
If $M$ contains an invertible element of norm strictly less than one,
the action is free. Nonzero marked elements $b$ are preserved by restricting to
$h([b])=1$. The constructions commute with isometric transport and with the
metric rescalings $d\mapsto d^r$, $r>0$.
\end{theorem}
\begin{proof}
The isometries \eqref{eq:shear} fix $U$ pointwise and induce the identity on
$Q_M$. They compose by multiplication of $h$, so their inverses are given by
$h^{-1}$. Lemma~\ref{lem:metric} proves the assertion about the metric.
Transport of structure gives the field identities and metric compatibility
for \eqref{eq:transport}. Suppose this transported addition equals the
original. Then $\theta_h$ is a field automorphism fixing $U$. For every
$z$ of norm less than one, $1+z\in U$, so $\theta_h(z)=z$. Choose a nonzero
$t$ of norm less than one. For each $x$, some $t^n x$ has norm less than one;
since $t$ is fixed, multiplicativity forces $x$ to be fixed. The resulting
identity on $G$ gives $h=1$. Rescaling changes the indexing of the filtration
but preserves every subgroup in it.
\end{proof}

In equal characteristic zero there is no corresponding uniform depth
rigidity. For example, on $\Q((T))$ with its $T$-adic metric, write
$x=T^n b\exp(w)$ with $b\in\Q^\times$ and $w\in T\Q[[T]]$.
The isometry $x\mapsto x\exp(v_2(b)T^m)$ fixes the residue and
uniformizer, and is the identity modulo $T^m$ on bounded elements.
Its transported law names $2$ by $2\exp(-T^m)$. This gives distinct
laws agreeing uniformly through arbitrarily prescribed finite depth.

\section{Perfectoid tilting}\label{sec:field-types}
\subsection{Metric tilting}
The metric of a perfectoid tilt is independent of the compatible
addition on the original monoid. The fixed inverse-limit monoid also
occurs in Joshi \cite[Theorem 3.2.2 and Corollary 3.3.1]{joshi2}.

Let $M$ be the underlying metrized monoid of a mixed-characteristic
perfectoid field of residue characteristic $p$. Define the multiplicative
inverse limit
\[
 M^{\flat}_p=\varprojlim_{x\mapsto x^p}M.
\]
Write a point as $x=(x_0,x_1,\ldots)$ with $x_{i+1}^p=x_i$.
\begin{theorem}[The metric tilt]\label{thm:tilt}
For any compatible perfectoid field addition of residue characteristic $p$ on
$M$, the underlying metrized monoid of its tilt is canonically $M^\flat_p$
with
\begin{equation}\label{eq:metric-tilt}
 N^\flat(x)=N(x_0),\qquad
 d^\flat(x,y)=\lim_{n\to\infty}d(x_n,y_n)^{p^n}.
\end{equation}
In particular the metric on this inverse limit does not depend on the chosen
compatible perfectoid addition. Multiplicative isometries transport to
componentwise isometries of this tilt. Transport of a field addition through
an isometry followed by tilting agrees with tilting followed by transport
through the componentwise isometry.
\end{theorem}
\begin{proof}
The standard multiplicative inverse-limit description of perfectoid tilting
\cite{perfectoid} identifies its addition in coordinates by
\begin{equation}\label{eq:tilt-addition}
 (x\mathbin{+^\flat}y)_i=\lim_{n\to\infty}(x_{i+n}+y_{i+n})^{p^n}.
\end{equation}
For odd $p$ apply this formula to the difference and take norms. For $p=2$
minus equals plus in the tilted field. If $x=y$ the desired limit of
coordinate differences vanishes. Otherwise the norms of the powered sums
converge to a positive number. Hence, for fixed $i=0$ and all sufficiently
large $n$, $N(x_n+y_n)>N(2y_n)$, since $N(y_n)$ tends to one (or $y=0$).
The ultrametric inequality then gives $N(x_n+y_n)=N(x_n-y_n)$. Thus in both
cases taking the continuous norm gives \eqref{eq:metric-tilt}. This shows, in particular,
that the limit defining the metric exists. The componentwise isometry
preserves every term of this limit. If the original isometry is viewed
as an isomorphism from the transported field law to the original law,
its componentwise action commutes with the displayed addition formula
and its limits. This proves the final assertion.
\end{proof}

For the ring of integers $S$ of a tilted law, the perfect prism
$(W(S),I)$ recovers the untilt as $\OO_K=W(S)/I$
\cite[Theorem 3.10]{prisms}. In the presence of a full cyclotomic
tower the fixed projection will specify $I$.

For $\C_p$ the group of shears is itself a principal-unit group in the tilt.
The valuation-character deformation of $\C_p$ occurs in
Chojecki \cite[Example 9.6]{chojecki}. The exact principal-unit
parameter and its fixed-prime subgroup can be read directly from the tilt.
\begin{theorem}\label{thm:cp}
Fix the metric and multiplication of $K=\C_p$ and normalize $v(p)=1$.
Let $U=1+\mm_K$ and $U^\flat=1+\mm_{K^\flat}$. There is a canonical
identification
\[
 \Hom(\Q,U)\simeq U^\flat.
\]
Consequently $U^\flat$ acts freely on compatible additions on the marked
monoid of $K$, fixing every unit point and all roots of unity. Relative to
the ordinary law, the point named by $p$ in the transported law for
$w=(w_0,w_1,\dots)\in U^\flat$ is $p w_0^{-1}$. The full quotient-preserving shear group
$\Hom(Q_M,U)$ is $U^\flat$, and fixing $p$ still leaves a free
$\Z_p(1)$-family.
\end{theorem}
\begin{proof}
The additive value group of $\C_p$ is $\Q$ with the chosen normalization.
Prime-to-$p$ power maps on $U$ are isomorphisms, by the unique Hensel root
congruent to $1$. Thus a homomorphism from $\Q$ to $U$ is uniquely determined
by the compatible sequence of its values at $p^{-n}$; conversely such a
sequence extends uniquely by taking prime-to-$p$ roots. This identifies the
Hom group with $\varprojlim_p U$. Under the multiplicative tilt description,
this limit is exactly $1+\mm_{K^\flat}$. Indeed reduction of the zeroth
coordinate of a tilted unit gives its residue under the canonical residue
field identification, and in the perfect residue field of $\C_p$ a compatible
sequence with zeroth residue $1$ has every residue $1$.

For the homomorphism $h_w$ so obtained define
$\theta_w(x)=x h_w(v(x))$ on nonzero points. This is the shear of
Theorem~\ref{thm:shear} factored through the value group. It fixes every
unit and is a multiplicative isometry. The action is free by that theorem,
and $\theta_w^{-1}(p)=p h_w(1)^{-1}=p w_0^{-1}$. The kernel of
$Q_M\to\Q$ is $\overline{\F}_p^\times$, prime-to-$p$ torsion,
which admits no nontrivial homomorphism to $U$. Thus every such shear
factors through the valuation. Finally the kernel of $w\mapsto w_0$
is $\varprojlim\mu_{p^n}=\Z_p(1)$, proving the last assertions.
\end{proof}

\subsection{The untilt projection}

For algebraically closed fields, even the inverse of the law-tilting
map has a numerical description. The local $p$th-power depth rule
also appears in Chojecki \cite[Theorem 9.5]{chojecki}. Iterating it
along a nearest-root sequence gives an exact formula for the
metric of the untilt. This is the stabilized Herbrand transform of
the multiplicative formal group: the Newton transform of
$(1+T)^{p^n}-1$ is
$\eta_n(r)=\min_{0\le i\le n}(n-i+p^ir)$, hence
$\eta_n(s/p^n)=\min_{0\le j\le n}(j+s/p^j)$. See Fargues
\cite[Appendix B, Lemmas B.8, B.11 and B.12]{fargues} and
Fargues--Fontaine \cite[Definition 2.3.12 and Proposition 2.3.13]{ff}
for ramification filtrations and valuations on torsion quotients.
Our metric formula applies before a field law is chosen, on the
fixed quotient of the multiplicative inverse limit. It is the projection, not merely the tilted
monoid, that retains the untilt.

\begin{theorem}[Inverse metric tilting]\label{thm:inverse-tilt}
Let $M$ be the multiplicative metric of an algebraically closed
complete rank-one field of characteristic zero and residue
characteristic $p$, with $v(p)=1$, and $P=M^\flat_p$ with zeroth
projection $q$. Tilting induces a bijection of algebraically closed
compatible laws
\[
                  \Add_{\mathrm{ac}}(M)\simeq\Add_{\mathrm{ac}}(P).
\]
For $X$ in the principal-unit subgroup of $P$ put
$s(X)=v^\flat(X-1)$. For $u$ principal in $M$,
\begin{equation}\label{eq:descendingmetric}
 v(u-1)=\max_{q(X)=u}g(s(X)),\qquad
              g(s)=\min_{j\ge0}(j+s/p^j),\quad g(+\infty)=+\infty.
\end{equation}
\end{theorem}
\begin{proof}
For $u\ne1$ choose $X$ of largest depth $s$ in its compact
cyclotomic orbit. In the normalization of Theorem~\ref{thm:ordinary-metric-tilt},
$\delta=1/(p-1)$. Its root-tower depth formula and the ultrametric
inequality give
\[
 v^\flat(X\varepsilon^a-1)=
       \min\left(s,\frac{p^{1+v_p(a)}}{p-1}\right).
\]
At a tie, a strictly greater depth would contradict maximality.
Integrate over the shells of $\Z_p$ in \eqref{eq:haar-metric}.
For $s\le p/(p-1)$ the integral is $s$. For
$p^j/(p-1)\le s\le p^{j+1}/(p-1)$ with $j\ge1$, the
first $j$ shells each contribute one, and the remaining ball
contributes $s/p^j$. This formula equals $g(s)$ (successive
terms cross at $p^{j+1}/(p-1)$). The identity element uses
$X=1$. Monotonicity of $g$ proves \eqref{eq:descendingmetric}.

Every compatible algebraically closed law on $M$ has characteristic
zero and residue characteristic $p$, by the torsion in the
multiplicative group and its principal subgroup; the cyclotomic
product normalizes $v(p)=1$. On $P$, absence of $p$-torsion forces
characteristic $p$. Theorem~\ref{thm:ordinary-metric-tilt} constructs
the untilt for each law upstairs using the same marked orbit and
primitive $\xi=\sum_{i=0}^{p-1}[\varepsilon^{1/p}]^i$.
Retilting is the identity on the fixed set, as the $j$th coordinate
is $q(X^{1/p^j})$. For an original law downstairs, its usual
sharp kernel contains $\xi$; both this element and a generator
of the kernel are primitive of degree one, so their quotient
has unit first Witt coefficient and is a unit. The resulting
quotient identification therefore agrees with the original
law by surjectivity of sharp. This proves bijectivity.
\end{proof}

\subsection{Recognition at one depth}

One can use uniform leading-term agreement to recognize a field
map. Compare the reconstruction of perfectoid fields from truncated
rings in \cite[Lemma 4.1, Theorem 4.11 and Corollary 4.12]{biinterpret}.
\begin{theorem}[Recognition of field embeddings]\label{thm:field-map}
Let $K$ be a complete rank-one valued field of characteristic
zero and residue characteristic $p$, with $K^\times$ $p$-divisible.
Let $f:K\to L$ be a multiplicative injection into a nonarchimedean
valued field, preserving zero and one, with
$f(\OO_K)\subset\OO_L$ and $|f(p)|_L<1$. Suppose for some $0\le c<1$
\[
                    |f(1+x)-1-f(x)|_L\le c
\]
for every $x\in\OO_K$. Then $f$ is a field embedding if and only
if $f(p)=p$. This last equality is automatic if $K$ contains a
primitive $p$th root of unity.

For an isometry the uniform error hypothesis can be tested on
a dense subset of $\OO_K$, or replaced by forward preservation
of the maximal three-row reading at one positive depth on all
bounded pairs.
\end{theorem}
\begin{proof}
Factoring out the larger summand gives the same error bound
for all bounded pairs. In the isometric case continuity extends
the test from any dense set. The three-row reading is maximal
exactly when $|y-1-x|\le |t|$ at the chosen scale. Taking
$y=1+x$ gives the test with $c=|t|$.

Suppose either $f(p)=p$ or $K$ contains a primitive $p$th
root. Then $L$ has characteristic different from $p$, by
injectivity in the first case and preservation of orders in
the second. Adding $p$ copies of one gives
$|p|_L\le\max(c,|f(p)|_L)<1$, so $L$ has characteristic zero
and residue characteristic $p$. Replace it by its completed
algebraic closure. Both fields are perfectoid. Indeed successive
roots of $p$ give nondiscreteness, and every integral element
has an integral $p$th root. Sharp is onto in both fields.

Apply $f$ coordinatewise to towers. For integral $X,Y$ write
$Z=X+^\flat Y$ and denote coordinates by lower-case letters.
Since sharp modulo $p$ is additive, $z_i=x_i+y_i+p e_i$ with
$e_i\in\OO_K$. Applying the bounded-pair estimate twice gives
\[
 |f(z_i)-f(x_i)-f(y_i)|_L\le \max(c,|f(p)|_L)<1 .
\]
Normalize the target valuation by $v(p)=1$. For integral
$u,w$ the binomial theorem gives
\[
 v(u^p-w^p)\ge\phi(v(u-w)),\qquad \phi(a)=\min(pa,1+a).
\]
For every $a>0$ the iterates $\phi^n(a)$ tend to infinity.
Take $i=j+n$ and compare the $p^n$th powers of $f(z_i)$ and
$f(x_i)+f(y_i)$. The former is $f(z_j)$, while the latter
tends to the $j$th coordinate of the tilted sum by
\eqref{eq:tilt-addition}.
Thus $f^\flat$ is additive on integral towers. This argument
requires no continuity of $f$.

In the first case take a tower $T$ above $p$. Then $[T]-p$
generates $\ker\theta_K$ and maps to zero under
$\theta_L W(f^\flat)$. In the second case choose a compatible
tower $\varepsilon=(1,\zeta_p,\ldots)$ by $p$-divisibility.
The generator
$\sum_{i=0}^{p-1}[\varepsilon^{1/p}]^i$ maps to zero for the
image tower. In each case the specified element lies in the
kernel and is primitive of degree one. For the cyclotomic
element its reduction modulo $p$ is
$(\varepsilon^{1/p}-1)^{p-1}$ of valuation one by the
cyclotomic product, and its residue Witt vector is $p$.
The primitive description \cite[Theorem 3.5.3]{kl} therefore
gives a ring map on integral untilts. On $X^\sharp$ it is
$f(x_0)$, hence agrees with $f$ everywhere by surjectivity
of sharp and passage to fractions. Field embeddings fix $p$,
and isometric field embeddings preserve all the readings.
\end{proof}

We apply the criterion to different additions on the same set.

\begin{theorem}\label{thm:one-depth}
Let $M$ be the multiplicative metric of a field $K$ as in
Theorem~\ref{thm:field-map}, and put $\OO_M=\{x:N(x)\le1\}$.
Suppose $K$ contains a primitive $p$th root of unity, or
restrict to laws for which the integer $p$ is the given element
of $K$. For any two such compatible field laws $+$ and $\oplus$,
\[
                  \sup_{a,b\in\OO_M}d(a+b,a\oplus b)
                 =\begin{cases}0&+=\oplus,\\1&+\ne\oplus.\end{cases}
\]
Fix any nonzero $t$ of norm less than one, and use $v(t)=1$ in the
section lengths. The binary readings
\[
    \ell_2\bigl(E((0,t),(-t,0),(tx,ty))\bigr)=3,
                          \qquad x,y\in\OO_M ,
\]
determine the compatible field law on $M$.
If $M$ is separable, the readings can be restricted to $x,y$ in any
countable dense subset of $\OO_M$.
\end{theorem}
\begin{proof}
The $p$th roots and the cyclotomic product force characteristic
zero, residue characteristic $p$ and the same norm of $p$ for
every law in the first case. In the second these follow from
$0<N(p)<1$. Completeness, rank one and $p$-divisibility are
inherited from $M$. Apply
Theorem~\ref{thm:field-map} to the identity multiplicative
isometry. Any uniform error $r<1$ on bounded pairs gives
equality. Since the errors are at most one, the dichotomy
follows. Agreement of maximal readings implies the successor bound
by taking $y=1+x$. If readings are restricted to a dense set, choose
$y$ in that set within $N(t)$ of the successor, and then use the
ultrametric inequality and continuity. This proves the final assertion.
\end{proof}

For an explicit reconstruction, choose for each bounded $x$ any
$y$ passing the binary test. For a bounded pair with larger nonzero
summand $a$, use $a$ times this representative for the successor
of the other summand divided by $a$. Use zero for the zero pair.
These choices approximate bounded addition with error at most
$N(t)$. Substituting them in \eqref{eq:tilt-addition} gives the
exact tilted law by the estimate just proved. Use the generator
of the Witt ideal given by the tower of roots of unity or by
a tower above the specified $p$. In the quotient the coordinate
$x_0$ is represented by $[X]$ for any tower $X$ above it.
This identifies the sum on the given bounded chart, hence everywhere.

The value $1$ in the dichotomy need not occur at an individual
pair. Use the shear $w=\varepsilon$ of Theorem~\ref{thm:cp},
which fixes $p$, and choose $b_n=p^{1/p^n}$ in a compatible
tower. Then
\[
             1\oplus_w b_n=1+\zeta_{p^n}b_n,\qquad
 v\big((1\oplus_w b_n)-(1+b_n)\big)
       =\frac1{p^n}+\frac1{p^{n-1}(p-1)} .
\]
The depths tend to zero. Since the shear preserves residue classes
of bounded elements, every individual error has norm strictly
less than one.

\begin{theorem}[The unmarked case]\label{thm:unmarked-untilts}
Let $K$ satisfy the field hypotheses of Theorem~\ref{thm:field-map}
and contain no primitive $p$th root of unity. Write
$d_\infty$ for uniform distance on bounded pairs. On the ball
$d_\infty(+,\oplus)<1$ of compatible field laws, the map
$\oplus\mapsto p_\oplus$, the sum of $p$ copies of one,
is an isometry into the sphere $N(t)=|p|$. Its image is a
union of open balls of radius $|p|$, including the ball about $p$.

More precisely, let $F=K^\flat$, $G_F$ its absolute Galois
group, and $T_t$ the unique tower above $t$. For $N(t)=|p|$
define the character
\[
 \chi_t(\sigma)=\sigma(\beta)/\beta\in\F_p^\times,\qquad
                         \beta^{p-1}=-T_t .
\]
The image consists exactly of the $t$ for which
\[
 H^0(G_F,\F_p(\chi_t))=H^1(G_F,\F_p(\chi_t))=0 .
\]
\end{theorem}
\begin{proof}
Here $p$ is odd and every element has a unique $p$th root.
Write depths in base $b=|p|^{-1}$, so $v(p)=1$. Every
compatible law has the same norm of its integer $p$. Indeed
for units $u$ arbitrarily close to one with $h=-\log_b d(u,1)$
the original law gives $-\log_b d(u^p,1)=1+h$ for large $h$.
In characteristic $p$ the result would be $ph$.
In any other characteristic it is $v(p_\oplus)+h$ for large
$h$ by the binomial theorem. This forces the assertion and
gives mixed characteristic for every law.

All these fields are perfectoid. For laws in the stated ball
the powering argument of Theorem~\ref{thm:field-map} gives
the same tilt $F$ on the same towers. When $p_\oplus=t$,
the kernel of the Witt projection contains the primitive element
$[T_t]-p$, hence is generated by it. Conversely for each point of the sphere
form the untilt
\[
                \OO_{K_t}=W(\OO_F)/([T_t]-p)
\]
by \cite[Theorem 3.5.3]{kl}. Its sharp map $q_t:F\to K_t$
is bijective exactly when $K_t^\times$ is uniquely
$p$-divisible. Indeed shifting towers makes the $p$th power
bijective upstairs, and unique roots construct the inverse.

We identify this condition over $F$. Under the finite
\'etale equivalence \cite[Theorem 3.5.6]{kl}, the Galois
module $\mu_p$ of $K_t$ has character $\chi_t$. To see this,
sharp in the corresponding finite extensions carries $\beta$
to a $(p-1)$st root of $-p$, preserving the action on ratios
by reduction of the Teichm\"uller roots. For a primitive
$p$th root $\zeta$, put $\pi=\zeta-1$. The cyclotomic
equation gives $\pi^{p-1}/(-p)\equiv1$ modulo the maximal
ideal. By Hensel's lemma a principal unit times $\pi$ is
a $(p-1)$st root of $-p$. The ratio of its conjugate to
itself reduces to $\sigma(\pi)/\pi$ modulo the maximal
ideal, which is $a\bmod p$ if $\sigma(\zeta)=\zeta^a$.
This proves the character assertion. The two vanishing
conditions now express injectivity and surjectivity of
$p$th powering by the Kummer sequence and Hilbert 90.

When the conditions hold, $q_tq_p^{-1}$ is a multiplicative
isometry from $K$ to $K_t$. It preserves norms. To check
distances it suffices to treat units relative to one. In
either field, for $u$ of depth $h=v(u-1)>0$ we have
\[
                      v(u^p-1)=\min(ph,1+h).
\]
Indeed the only possible cancellation occurs at
$h=1/(p-1)$. If it occurred,
$\Phi_p(1+(u-1)Z)/p$ would be integral with reduction
$1-Z^{p-1}$. Lifting the simple root one would supply a
primitive $p$th root. Now for a principal unit $U\ne1$
of $F$ of depth $s$, its $j$th coordinate in either field
has depth $s/p^j$ for all sufficiently large $j$.
Indeed \eqref{eq:metric-tilt} gives $p^jh_j\to s$ for the
coordinate depths $h_j$. Eventually $h_j<1/(p-1)$, so
$p^jh_j$ is constant by the recursion. Iterating back gives
equal coordinate-zero depths. Reduction detects principal
units in both fields, proving the isometry.

Transport the field laws via these isometries. The integer
$p$ of the transported law is $t$ since $q_t(T_t)=p$.
For distinct admissible $t,u$ choose $A\in F$ of valuation
$a=v(t-u)$. In both untilts $[T_t]-[T_u]$ has valuation $a$
by the isometry. Divisibility by the image of $[A]$ in both
valuation rings gives
\[
               ([T_t]-p,[A])=([T_u]-p,[A]).
\]
The common quotient matches all integral sharp values, so
all bounded sums agree to depth $a$. Conversely, adding $p$
copies of one shows that the distance of the two integers
is at most the uniform error. Thus the distance of the laws
is exactly $d(t,u)\le |p|<1$. Any original law in the open
unit ball is recovered by its primitive quotient since the
sharp identification preserves every zeroth coordinate.

Finally $d(t,u)<|p|$ makes $T_t/T_u$ a principal unit of $F$,
hence a $(p-1)$st power there. The character is constant
on this ball. Since $p$ itself is admissible, distinct laws
agreeing to any prescribed finite depth occur.
\end{proof}

Such fields exist. Take a maximal algebraic subextension of
$\overline\Q_p/\Q_p$ all of whose finite subextensions have
$p$-power degree, using unions of chains, and complete it.
Before completion every element already has a $p$th root.
Otherwise $X^p-a$ would be irreducible, since a root of degree
$d<p$ gives $a^d$ a $p$th power by the norm and $(d,p)=1$.
Adjoining a root preserves the degree condition. Indeed any
finite list in the enlarged field is defined over a finite
subextension together with that root, whose polynomial is
still irreducible over the smaller field. This contradicts
maximality. Completion
preserves $p$-divisibility by Hensel's lemma near one. The
value group is $\Z[1/p]$, excluding $1/(p-1)$.

\subsection{Finite addition tables}

Recognition at one depth requires a uniform measurement on the unit ball.
For a finite set of points we obtain the opposite conclusion. To compare
two completed fields, interpolate the table in their common subfield and
extend the resulting isometry of tilted principal units.

\begin{theorem}[Interpolation of finite tables]\label{thm:mutual-tables}
Let $K,L$ be algebraically closed complete valued extensions of $\C_p$,
separable as metric spaces, with normalized value group $\Q$ and residue
field $\overline\F_p$. Identify their copies of $\C_p$.
Given a finite extension $E/\Q_p$ inside $\C_p$, a finite set
$S\subset\C_p$ and any finite list of exact sums $a_i+b_i=c_i$ in $K$,
there is a surjective multiplicative isometry $f:K\to L$ with
\[
 f|_E=\id,\qquad f|_S=\id,\qquad f(a_i)+f(b_i)=f(c_i)
 \quad\text{for all }i.
\]
Every entry $f(a_i),f(b_i),f(c_i)$ belongs to the common $\C_p$.
The map fixes all roots of unity and any specified compatible rational
powers of $p$ in the common subfield.
\end{theorem}
\begin{proof}
For $A=K,L$, or $A=\C_p$, let $V_A=1+\mm_{A^\flat}$. It is a
$\Q_p$-vector space by continuous exponentiation, with vector addition
given by multiplication. For a nonidentity element $X$ put
$s(X)=v^\flat(X-1)$ and $\|X\|=1/s(X)$, with $\|1\|=0$.
Prime-to-$p$ powers preserve depth and $p$th powers multiply it by $p$.
Integer powers extend by continuity to $\Z_p$ and by perfectness to
$\Q_p$. The resulting norm is homogeneous and ultrametric. Its
Cauchy condition is exactly depth of quotients tending to infinity;
hence the space is complete. These spaces are separable: the countable
multiplicative inverse limit is metrizable with the subspace topology
of the countable product of the original separable field spaces on
bounded elements, by the usual tilt description. This is the
principal-unit instance of the Banach-space structure in
\cite[before Proposition 2.3.9]{ff}; related actions on untilts
appear in \cite[Theorem 5.21.1]{joshi}.

At every positive rational depth $r$, the associated graded group is
$\overline\F_p$ additively: divide the leading term of $X-1$ by a
fixed element of valuation $r$. Each such piece has countably
infinite dimension over $\F_p$.

By Lemma~\ref{lem:space-extension}, any linear isometry of
matched finite-dimensional subspaces extends to the entire
principal-unit spaces. Its proof also provides orthogonal bases
extending those of any prescribed finite-dimensional subspace.

\smallskip\noindent
\emph{Interpolation in the common subfield.}
Adjoin to $S$ every entry of the table already in $\C_p$.
Fix a compatible cyclotomic tower $\varepsilon$ in the common tilt.
Let $W$ be the finite-dimensional span in $V_{\C_p}$ of this tower
and lifts of a finite set of topological generators of the principal
units of $E$, the principal factor of a uniformizer of $E$, and the
principal factors of the nonzero elements of $S$. The generators
exist by deep logarithms and the finite quotient of the principal
unit group. Use common rational powers of $p$ as valuation section
and the Teichm\"uller roots as residue section.

List all distinct nonzero points in the finite table as
$x_i=\alpha_i u_i$, where $\alpha_i$ is in these common sections
and $u_i$ is principal. Choose a lift $X_i\in V_K$ of each $u_i$.
Take an orthogonal basis $b_j$ of the span of $W$ and the $X_i$,
extending one of $W$. By scaling the basis vectors by powers of $p$,
arrange that
\[
                   X_i=\prod_j b_j^{a_{ij}},\qquad a_{ij}\in\Z_p .
\]
Let $s_j=s(b_j)$. For sufficiently large $N$, the $N$th coordinate
$z_j$ of each tower has depth $r_j=s_j/p^N<1/(p-1)$, by the strict
binomial recurrence in the proof of Theorem~\ref{thm:ordinary-metric-tilt}.
For each basis vector outside $W$, choose a closed ball over $\C_p$
containing $z_j$ after extension to $K$ whose points differ from $z_j$
by depth strictly greater than $r_j$. Such a ball exists because the
extension is immediate: match the leading term of $z_j-1$ in the
common subfield and choose a rational radius exponent strictly between
$r_j$ and the depth of that match. Keep the coordinates from $W$
constant.

On the product of these strict closed balls the functions
\[
                  F_i(Z)=\alpha_i\prod_j Z_j^{p^N a_{ij}}
\]
are analytic over $\C_p$. Indeed the binomial series of a
$\Z_p$-exponent converges uniformly on each ball inside $|Z-1|<1$.
Use the zero function for zero entries. Impose all equations
$F_i+F_k=F_l$ of the given table. Their original coordinates form a
$K$-point, so the quotient affinoid algebra is nonzero.
For entries from $\C_p$ all the chosen lifts belong to $W$,
since two lifts differ by $\varepsilon^{\Z_p}$.
The affinoid Nullstellensatz gives a $\C_p$-point, since
$\C_p$ is algebraically closed
\cite[Theorem 1.1.5]{conrad}. Thus all the sum equations hold exactly.

Lift the new coordinates $z'_j$ to compatible towers $b'_j$ in
$\C_p$, keeping the original towers on $W$. Inside $V_K$ we have
$s(b'_j/b_j)>s_j$. To see this, choose a depth $d$ strictly between
$r_j$ and both $v(z'_j/z_j-1)$ and $1/(p-1)$.
Every successive $p$th root of a unit of depth at least $d$ has depth
at least $d/p$, since a smaller one would be below the breakpoint
and its $p$th power would have depth less than $d$. Iterating and taking
the scaled limit gives at least $p^N d>s_j$. This argument includes
the case $z'_j/z_j=1$. Thus every basis vector is perturbed by
strictly less than its norm. Orthogonality shows that
$b_j\mapsto b'_j$ is an isometry of the finite span fixing $W$:
in each nonzero finite linear combination the perturbation has norm
strictly below the maximum term norm, which is the norm of the
original combination.

Include the image in $V_L$ and apply the extension argument.
The result fixes the entire Tate lattice $\varepsilon^{\Z_p}$.
It descends to an isometry of the principal units by the maximum
formula \eqref{eq:descendingmetric}. Extend multiplicatively using
the chosen valuation and residue sections; Lemma~\ref{lem:metric}
then gives the isometry of fields as multiplicative metric spaces.
The lifts fixed in $W$ and continuity fix all of $E$ and $S$.
On each $x_i$ the resulting value is exactly $F_i(z')$, because
taking the $N$th coordinate to its $p^N$th power gives the sharp value.
These values satisfy the equations of the table.
\end{proof}

\begin{theorem}\label{thm:all-cp-laws}
Every compatible field law on the metrized multiplicative monoid
of $\C_p$ is algebraically closed.
\end{theorem}
\begin{proof}
The multiplicative group has roots of unity of every order, so
the characteristic is zero. The residue multiplicative group,
determined by the metric through \eqref{eq:extension}, is
$\overline\F_p^\times$. Its elements all have finite order,
prime to $p$, and every prime-to-$p$ order occurs. In residue
characteristic zero the image of the integer $2$ would have
infinite order. In positive residue characteristic $q\ne p$
there could be no element of order $q$. Thus the residue
characteristic is $p$. The residue field is algebraic over
$\F_p$ and contains every finite extension of $\F_p$, by the
existence of elements of order $p^d-1$ for every $d$. It is
algebraically closed.

Let $L$ be a finite Galois extension of the new field $K$.
Completeness gives a unique extension of the valuation. The residue
extension is trivial, and a finite-index ordered overgroup of the
divisible group $\Q$ equals $\Q$. Thus for each $0\ne x\in L$ we
can match its value and leading residue by $c\in K$ with
$|x-c|<|x|$.

If a Galois element $\sigma$ has prime order $\ell\ne p$, then
$|\sigma^ix-x|\le |x-c|$ for every $i$. The averaging projection
\[
              P=\ell^{-1}\sum_{i=0}^{\ell-1}\sigma^i
\]
satisfies $|Px-x|<|x|$ for every nonzero $x$, since $|\ell|=1$.
An injective projection is the identity, forcing $\sigma=1$.
Thus the Galois group is a $p$-group. A nontrivial such group
has a quotient of order $p$, while $\mu_p\subset K$ and
$K^{\times p}=K^\times$ exclude a cyclic extension of degree
$p$ by Kummer theory. Characteristic zero now gives algebraic
closedness.
\end{proof}

\begin{corollary}
\label{thm:finite-tables}
On the multiplicative metric of $\C_p$, every topological isomorphism
type of compatible field law which occurs is dense
among the laws for exact agreement on finite addition tables.
In particular, for any finite extension $E/\Q_p$ contained in $\C_p$
and any finite list of pairs $(a_i,b_i)$ there is a compatible
field law $\oplus$ satisfying
\[
  \oplus|_{E\times E}=+,qquad
  a_i\oplus b_i=a_i+b_i,\qquad
  (\C_p,\oplus)\not\simeq_{\rm top.field}\C_p .
\]
The comparison can fix the indicated roots of unity and rational
powers of $p$. In contrast a table on all pairs from a countable dense
subset determines a continuous law uniquely.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:all-cp-laws} each compatible law is algebraically
closed. It has characteristic zero, with the same numerical normalization $v(p)=1$ as in
Theorem~\ref{thm:inverse-tilt}. It contains an isometric copy of
$\C_p$ by completing its algebraic closure of the prime field.
Its value group, residue multiplicative group and separability
are as in Theorem~\ref{thm:all-cp-laws}. Apply
Theorem~\ref{thm:mutual-tables} with any two laws, after identifying
copies of $\C_p$, and pull the target law back through the isometry.
For the specific nonisomorphic type, Kedlaya--Temkin
\cite[Theorem 1.3 and its proof]{kt} give a proper perfectoid extension
$L$ of $\C_p$ with $L^\flat\simeq\C_p^\flat$ as topological fields
but $L$ not topologically isomorphic to $\C_p$. Both are algebraically
closed, immediate over $\C_p$ and separable: the tilts have the
topological field type of a completed algebraic closure of
$\F_p((t))$, which has a countable dense subfield, and the untilt
projection is continuous and surjective. Thus this $L$ is admissible
in the theorem. Finally equality on all pairs from a dense set implies
equality of any two continuous binary operations.
\end{proof}

\begin{corollary}\label{cor:compact-laws}
On the multiplicative metric of $\C_p$, every occurring topological
isomorphism type of compatible field law is dense in
the compact-open topology on the space of additions. The topology
of uniform convergence on the entire bounded chart
$\OO_M\times\OO_M$ is discrete.
\end{corollary}
\begin{proof}
Every compatible addition is $1$-Lipschitz in the maximum metric on
$M\times M$. Given a compact set of pairs and $\epsilon>0$, choose a
finite $\epsilon$-net. Theorem~\ref{thm:finite-tables} gives a law
of the prescribed type agreeing exactly on this net. The ultrametric
inequality bounds its distance from the given law by $\epsilon$
uniformly on the compact set. One can retain any further finite
table at the same time. This proves compact-open density. Discreteness
on the bounded chart is Theorem~\ref{thm:one-depth}.
\end{proof}

A terminating computation that queries addition at finitely many
positions cannot distinguish the field types, even when the queries
are adaptive. Preserve its intermediate sums; its other inputs
(multiplication and the metric) are fixed.

In particular, preserve the intermediate sums needed to compute all
minors in a finite list of section matrices from
Section~\ref{sec:four}. Multiplication is already fixed. A law
of another field type given by the corollary then has identical
invariant valuations for this list, hence identical readings at
every depth. Thus even adaptive readings of arbitrary precision
require infinitely many positions to distinguish the field types.

\appendix
\section{Weighted jet evaluations}\label{app:jets}

The four-point criterion persists in high bidegrees. The ranks of
the jet maps belong to fat-point interpolation on the quadric
(compare \cite{fatpoints,sixpoints}). The valuation problem asks
for one minor that attains all the rank thresholds at once, at
a cost independent of the weights. Fix four pairs
$P_i$ as in Theorem~\ref{thm:four}. At every point fix primitive
integral coordinates and integral local frames, independently of $k$
and $R$. For $k\ge1$ write $V_k=H^0(\mathbf P^1\times\mathbf P^1,\OO(k,k))$,
$b_k=(k+1)^2$, and use the monomial coefficient lattice.
Let $J_{i,a,b}$ denote the Hasse jet of order $(a,b)$ in the
local frame at $P_i$. For $0\le\rho\le1$, put
$m=\lfloor k\rho\rfloor$. Impose the valuation inequalities
\[
                  v(J_{i,a,b}f)\ge R(m-a-b)
                   \qquad(a+b<m,\ 1\le i\le4)
\]
for a positive integer $R$, with the valuation normalized by one
chosen nonzero element of positive depth. Write $L_{k,R}$ for
the valuation colength of the resulting lattice and define
\[
       \Delta_{k,R}(\rho)=
        \frac{4R\binom{m+2}{3}-L_{k,R}}{Rkb_k}.
\]

\begin{theorem}\label{thm:jet-profile}
Let $r_j$ be the rank of the simultaneous jet map of orders
strictly below $j$. There is a constant $C$ depending on the
configuration and the fixed frames such that for every $0\le m\le k$
and every $R\ge1$,
\begin{equation}\label{eq:jet-cost}
              0\le R\sum_{j=1}^m r_j-L_{k,R}\le C k^3 .
\end{equation}
Consequently
\[
     \Delta_{k,R}(\rho)=\int_0^\rho D(x)\,dx+
                          O(k^{-1})+O(R^{-1})
\]
uniformly for $0\le\rho\le1$. On a common projective-linear graph
the function is $D(x)=(2x-1)_+^2$. Off such a graph it is
\[
 D(x)=\begin{cases}
 0&0\le x\le 2/3,\\
 2(3x-2)^2&2/3\le x\le 3/4,\\
 2x^2-1&3/4\le x\le1.
 \end{cases}
\]
Thus at $\rho=2/3$ the limiting deficit is $1/162$ on the
graph and zero off it. At $\rho=4/7$ it is $1/2058$ on the
graph and zero off it.
\end{theorem}
\begin{proof}
For integral rows of weights $w\ge0$, adjoining the
coordinate rows of weight zero, valuation-ring elimination gives
the colength as
\[
                   \max_B\left(\sum_{i\in B} w_i
                                          -v(\det J_B)\right).
\]
Indeed the dual lattice is generated by the rows multiplied by
an element of valuation $-w$ and the coordinate rows. Its top
exterior power gives the formula. At weight at least $R(m-j+1)$
a row basis contains at most $r_j$ rows, proving the first inequality
in \eqref{eq:jet-cost}. We construct $r_m$ jet rows attaining each
threshold, together with $r_m$ columns whose determinant on them
has valuation $O(k^3)$.

Suppose first all four points lie on the graph of a bidegree
$(1,1)$ form $F$. If $4j>2k$, restriction to the graph
has more zeros than its degree and forces divisibility by
$F$. Division decreases all four orders by one and both
bidegrees by one. Each forced step contributes $2k+1$
at the current degree $k$ to the jet rank by subtracting
the dimensions of the two full section spaces. Repetition
and the ordinary jet rank bound at the first unforced step give
\[
 r_j\le\sum_{a<j}\min(4(j-a),2k-2a+1).
\]
For the opposite inequality move the graph to the diagonal with
four distinct integral coordinates $z_i$ and use the local
parameters $X-z_i,Y-X$. At normal order $a<m$ select the first
$n_a=\min(4(m-a),2k-2a+1)$ tangential rows, by increasing
order across the four points. Against them take the columns
\[
 (Y-X)^a X^{b'}Y^{h-b'},\qquad
                  0\le h<n_a,\quad b'=\min(h,k-a).
\]
Homogenize in bidegree $(k,k)$. In increasing normal order
the matrix is triangular by blocks; on the diagonal its rows
are the successive tangential jets of $1,X,\ldots,X^{n_a-1}$.
With row counts $h_i$ at the four points the confluent
Vandermonde determinant is
$\prod_{i<i'}(z_{i'}-z_i)^{h_i h_{i'}}$. Its valuation is
$O(k^2)$. The entire minor therefore costs $O(k^3)$.
Below each threshold $j$ the chosen rows attain the displayed
rank bound. Coordinate and local frame changes cost $O(k)$ per
row or column, since their denominators are powers of finitely
many fixed nonzero elements to exponents $O(k)$. A transformed
jet of order $j$ uses only rows of order at most $j$.
Thus after a common clearing of valuation $O(k)$ the
transformed weighted rows lie in the original weighted
lattice. Completing the minor with coordinate rows and using
Cauchy--Binet gives the same cost $O(k^3)$ there.
The missing rank $4\binom{j+1}{2}-r_j$ is
$k^2(2j/k-1)_+^2+O(k)$.

Off the graph let $F_i$ be the graph through the other three
points and $B=\prod_i F_i$. The three graphs through each
$P_i$ have distinct tangents, as two meeting twice already
account for their intersection number. For $3j\le2k-2$ the
leading terms of sections vanishing to order $j$ can be
specified independently at the four points. Use
\[
       F_i^{k-j}\prod_{h\ne i}F_h^{n_h},
       \qquad\sum n_h=j,\qquad n_h\le k-j-1 .
\]
At $P_h$ for $h\ne i$ the order is $k-n_h>j$.
At $P_i$ the three initial linear forms, after a linear
change and rescaling, are $X,Y,X+Y$. Products with each
exponent at most $s=k-j-1$ span all binary forms of degree
$j\le2s$. For a monomial whose $X$-exponent exceeds $s$,
factor off $X^s$ and expand the remaining power of $X$
as $((X+Y)-Y)^{a-s}$; exchange variables for the other
case. Thus the rank increment at order $j$ is $4(j+1)$.

For larger $j$ set $t=(3j-2k)_+$. After $h<t$ divisions by
a triple graph $F_i$, the three required zeros on that graph
have total order at least $3(j-h)>2(k-h)$. Hence $F_i^t$
divides the section for every $i$. The four factors are
distinct, so $B^t$ divides it. The remaining degree and
order are $k'=k-4t$, $j'=j-3t$. If $k'<0$ the space is zero.
Otherwise $0\le j'\le 2k'/3$. Division by $B^t$ identifies the
kernel of the jet map at order $j$ with the vanishing space
of order $j'$ in bidegree $(k',k')$. For every order $a<j'$,
$3a\le 2k'-3$; the preceding cap construction in degree $k'$
therefore gives full rank $4(a+1)$ on the successive leading
terms. Thus for $k'\ge0$ the exact kernel dimension is
$(k'+1)^2-4\binom{j'+1}{2}$. This formula and the zero kernel for
$4j>3k$ give the off-graph missing rank $k^2D(j/k)+O(k)$.

\smallskip\noindent
\emph{Simultaneous leading terms.}
At each order $0\le j<m$ we need a basis of the image in the
degree-$j$ symbols at the four points of the sections vanishing
to order $j$. If the vanishing space is zero, take no rows.
After extracting $B^t$, write the remaining degree and order
as $e,d$ and put $D'=2e-3d$. Initially $e=k'$, $d=j'$ and
$D'\ge0$. More generally write $B^r$ for the common factor
already extracted, so $e+4r=k$ and $d+3r=j$. Multiplication
by the initial form of $B^r$ is injective on the symbols at
each point. For $D'\ge2$ the capped products above give the
whole residual symbol space.

For $D'=0,1$ restrict to the four triple graphs. On $F_i$
the restriction, after removal of the three required zeros
of multiplicity $d$, is a section of degree $D'$ on
$\mathbf P^1$. For $n\ge1$ use the following sections, for
each $i$:
\[
\begin{array}{c|c|c}
 D' &(e,d)&\text{section}\\ \hline
 0 &(3n,2n)&\displaystyle\prod_{h\ne i} F_h^n\\[3pt]
 1 &(3n+2,2n+1)&\displaystyle F_l^n\prod_{h\ne i,l}F_h^{n+1}
                   \quad(l\ne i).
\end{array}
\]
In the second row choose two distinct indices $l\ne i$.
Each section vanishes on all the other graphs. On $F_i$ the
first restriction is a nonzero constant after removing the
zeros. In the second row the residual linear section vanishes at
$P_l$ and is nonzero at the other two prescribed points, since
the graphs intersect transversely. The restriction matrices
at the chosen points are therefore one-by-one or antidiagonal
two-by-two blocks. These evaluations use just the symbols of
order $d$ in the tangent directions to $F_i$.

The kernel of all four restrictions consists of multiples of
$B$. When $e<4$ it vanishes. Otherwise division leaves degree
$e-4$ and order $d-3$, increasing $D'$ by one and $r$ by one.
These new sections have zero entries in the tangent rows just
chosen. At most two divisions reach the capped range or a small
case. The cases $n=0$ are $(0,0)$, with one constant, and $(2,1)$.
In degree two the four values are independent by the cap at
order zero. Vanishing twice would force divisibility by $B$.
Thus the latter symbol space has dimension five and we may
fix five independent sections with five independent rows.

\smallskip\noindent
\emph{Cost of the blocks.}
Take fixed integral equations for the $F_i$. At $P_l$ choose
linear coordinates $U,V$ on the tangent space with $U$ the
initial form of $F_i$ and $V$ that of a second graph through
$P_l$. The initial form of $B$ is
$cUV(\alpha U+\beta V)$ with $c\alpha\beta\ne0$.
On a symbol divisible by this form to power $r$, extraction
of the coefficient of $U^rV^{2r+d}$ reads the residual
coefficient of $V^d$ multiplied by $(c\beta)^r$. This gives
exactly the tangent rows above and kills every deeper block.
The opposite extreme reads the coefficient of $U^d$ with
factor $(c\alpha)^r$, so the fixed small cases also have cost
$O(k)$ per row. Every nonzero entry used in the diagonal or
antidiagonal restriction blocks is a product of powers of
fixed nonzero scalars with total exponent $O(k)$.

In the capped range the expansions in $X,Y,X+Y$ give the
binary monomials by column combinations of denominator
valuation at most $C_1 k$. Indeed only fixed changes of
linear coordinates, powers of fixed scalars and integral
binomial coefficients occur. Multiplication by the common
symbol of $B^r$ gives a triangular block on the rows indexed
by the monomials times its lexicographically first monomial.
The first monomial of a product is the product of the first
monomials, so the diagonal valuations again cost $O(k)$.
All changes of tangent rows preserve the order and have the
same linear bound on denominators.

Ordering the blocks by $j$, then by $r$, gives a triangular
matrix since the chosen sections vanish at all lower orders.
The restriction and kernel calculation gives exactly
$r_{j+1}-r_j$ rows at order $j$. Clearing denominators in the
row and column changes costs $O(k^3)$ in all. Cauchy--Binet
selects an original minor with the same row counts at each
order and valuation at most $Ck^3$. Completing by the
complementary coordinate rows proves \eqref{eq:jet-cost}.

Finally $4\binom{m+2}{3}=\sum_{j=1}^m4\binom{j+1}{2}$.
Substitute the missing ranks into \eqref{eq:jet-cost} and
divide by $Rkb_k$. The rank errors and the Riemann sum cost
$O(k^{-1})$ uniformly, and the determinant costs $O(R^{-1})$.
On the graph the integral is $(2\rho-1)_+^3/6$, giving the
two stated values.
\end{proof}


\begin{thebibliography}{99}
\bibitem{fatpoints} E. Carlini, M. V. Catalisano and A. Oneto, \emph{On the Hilbert function of general fat points in $\mathbf P^1\times\mathbf P^1$}, \url{https://arxiv.org/abs/1711.06193}.
\bibitem{sixpoints} E. Guardo and B. Harbourne, \emph{Resolutions of ideals of six fat points in $\mathbf P^2$}, \url{https://arxiv.org/abs/math/0506611}.
\bibitem{biinterpret} S. Rideau-Kikuchi, T. Scanlon and P. Simon, \emph{The tilting equivalence as a bi-interpretation}, \url{https://arxiv.org/abs/2505.01321}.
\bibitem{prisms} B. Bhatt and P. Scholze, \emph{Prisms and prismatic cohomology},
 Ann. of Math. \textbf{196} (2022), 1135--1275.
\bibitem{perfectoid} P. Scholze, \emph{Perfectoid spaces},
 Publ. Math. IH\'ES \textbf{116} (2012), 245--313.
\bibitem{gestalten} P. Scholze, \emph{Geometry and higher
 category theory}, notes on joint work with G. Stefanich, February 2026,
 \url{https://people.mpim-bonn.mpg.de/scholze/Gestalten.pdf}.
\bibitem{connes} A. Connes and C. Consani, \emph{Characteristic one,
entropy and the absolute point}, \url{https://arxiv.org/abs/0911.3537}.
\bibitem{connelly} E. Connelly, S. Agarwal, A. Ergur and R. R. Thomas,
\emph{The geometry of rank drop in a class of face-splitting matrix
products: Part I}, Adv. Geom. \textbf{24} (2024), 369--394,
\href{https://doi.org/10.1515/advgeom-2024-0016}{doi:10.1515/advgeom-2024-0016}.
\bibitem{chojecki} P. Chojecki, \emph{Arithmetic shtukas with moving
legs and arithmetic descent},
\url{https://www.ulam.ai/archive/arithmetic_shtukas.pdf}.
\bibitem{ff} L. Fargues and J.-M. Fontaine,
\emph{Courbes et fibr\'es vectoriels en th\'eorie de Hodge $p$-adique},
Ast\'erisque \textbf{406} (2018), Propositions 2.3.9--10 and Example 2.3.11.
\bibitem{kt} K. S. Kedlaya and M. Temkin, \emph{Endomorphisms of
power series fields and residue fields of Fargues--Fontaine curves},
\url{https://arxiv.org/abs/1506.00742}.
\bibitem{conrad} B. Conrad, \emph{Several approaches to non-archimedean
geometry}, in $p$-adic Geometry, University Lecture Series \textbf{45},
AMS, 2008, \url{https://math.stanford.edu/~conrad/papers/aws.pdf}.
\bibitem{joshi} K. Joshi, \emph{Construction of Arithmetic
Teichm\"uller Spaces I}, \url{https://arxiv.org/abs/2106.11452v5}.
\bibitem{kl} K.~S. Kedlaya and R. Liu, \emph{Relative $p$-adic Hodge theory:
Foundations}, \url{https://arxiv.org/abs/1301.0792}.
\bibitem{jugendtraum} P. Scholze, \emph{Ein Jugendtraum},
\url{https://people.mpim-bonn.mpg.de/scholze/Jugendtraum.pdf}.
\bibitem{flenner} J. Flenner, \emph{Relative decidability and definability in henselian valued fields}, J. Symbolic Logic \textbf{76} (2011), 1240--1260.
\bibitem{linzi} A. Linzi, \emph{Notes on valuation theory for Krasner hyperfields}, \url{https://arxiv.org/abs/2301.08639}.
\bibitem{lee} J. Lee, \emph{Hyperfields, truncated DVRs and valued fields}, \url{https://arxiv.org/abs/1809.02483}.
\bibitem{pagano} C. Pagano, \emph{Jump sets in local fields}, \url{https://arxiv.org/abs/1810.09975}.
\bibitem{joshi2} K. Joshi, \emph{Construction of Arithmetic Teichm\"uller Spaces I$\frac12$: Deformations of Number Fields}, \url{https://arxiv.org/abs/2305.10398}.
\bibitem{fargues} L. Fargues, \emph{Application de Hodge--Tate duale d'un groupe de Lubin--Tate, immeuble de Bruhat--Tits du groupe lin\'eaire et filtrations de ramification}, \url{https://arxiv.org/abs/math/0604252}.
\end{thebibliography}
\end{document}